\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,array}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Volume Form of Hadwiger's (1957) Illumination Bound Holds for Every Finite Set in a Product of Ellipsoids},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[A volume form of Hadwiger's illumination bound]{A Volume Form of Hadwiger's (1957) Illumination Bound Holds for Every Finite Set in a Product of Ellipsoids}
\author{Dave Goel}
\subjclass[2020]{Primary 52A40; Secondary 52A20, 52C17, 60D05}
\keywords{illumination of convex bodies, Hadwiger's covering conjecture, unions of translates, sumset volume, ellipsoids, products of convex bodies, random hyperplanes, spherical Voronoi cells}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\sphere}{S^{n-1}}

\newcommand{\one}{\mathbf{1}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25710556}{December 28, 2026, 08:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GHSJT.SJHJX}{mathpreprints.org/GHSJT.SJHJX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A direction illuminates a point $x$ of a convex body $K$ if a short step from $x$ in this direction ends in the interior of $K$. For a set $X$ of points of $K$ we compare the least number of directions that illuminate all of $X$ with the volume ratio $|X+K|/|K|$. This ratio is at most $2^d$ in dimension $d$, so a bound by it for all convex bodies would give the upper bound in Hadwiger's illumination conjecture. We do not prove this in general. We prove that the number of directions is at most $|X+K|/|K|$ for every finite set $X$ in every finite product of ellipsoids. We prove the same bound for every set $X$, finite or infinite, in three further cases: in a product of ellipsoids, when every coordinate of $X$ in an ellipsoid of dimension at least three is a boundary point or the center; in a product of ellipsoids of dimension at least $2048$; and in a cone over an ellipsoid or a truncation of such a cone parallel to its base. In the first case centrally symmetric convex bodies that tile space by a lattice are allowed as further factors. In the second case one further factor is allowed, for example a product of intervals, planar ellipses and such tiles. The proofs assign the directions at random and compare the expected number of directions used with the volume, by means of a spherical Voronoi formula, Gaussian sign changes, and the boundary arcs of a union of disks. For cones and their truncations we bound the overlaps among four translates.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/GHSJT.SJHJX}{mathpreprints.org/GHSJT.SJHJX} and \href{https://github.com/david44hello/paper_illumination_volume_bound_ellipsoids/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 08:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25710556}{doi:10.5281/zenodo.25710556} (latest \href{https://doi.org/10.5281/zenodo.25710555}{25710555}) \textperiodcentered{} \href{https://github.com/david44hello/paper_illumination_volume_bound_ellipsoids/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_illumination_volume_bound_ellipsoids/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{intro}

Let $K$ be a convex body in $\R^d$, that is, a compact convex set with
nonempty interior. A nonzero vector $v$ \emph{illuminates} a point
$x\in K$ if $x+tv\in\intr K$ for some $t>0$. We also call $v$ a light
that serves $x$. An interior point accepts every light. For a set
$X\subset K$ of targets let $m_K(X)$ be the minimum number of nonzero
vectors such that each point of $X$ is illuminated by at least one of
them, with $m_K(\varnothing)=0$. We compare this number with the volume
ratio
\[
 V_K(X)=\frac{|X+K|}{|K|},\qquad
 X+K=\{x+k:x\in X,\ k\in K\},
\]
where $|\cdot|$ is Lebesgue volume. The set $X+K$ is the union of the
translates of $K$ by the targets. Our question is when
\begin{equation}\label{goal}
 m_K(X)\le V_K(X)
\end{equation}
holds. Both sides are unchanged when an invertible affine map is applied
to $K$ and $X$. Equality holds for a single target, and for the set of
all vertices of a cube, where both sides are $2^d$.

The question is motivated by Hadwiger's conjecture of 1957 \cite{H}, in
the illumination form of Boltyanski \cite{Bo}: the boundary of every convex body in $\R^d$ can be
illuminated by $2^d$ directions, and fewer suffice unless the body is a
parallelotope. Since $X+K\subset 2K$ we always have $V_K(X)\le2^d$.
Thus \eqref{goal} for all convex bodies and all target sets would give
the upper bound $2^d$. In this sense \eqref{goal} is a volume form of
Hadwiger's bound, with a number that depends on the targets in place of
$2^d$. We do not prove this general statement. We prove
\eqref{goal} for the bodies and target sets in the first part of
Table~\ref{results}. For
the whole boundary of these bodies one often needs far fewer than $2^d$
lights, for example $d+1$ for a ball. The content of \eqref{goal} is a
bound that depends on the particular target set.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\toprule
Body $K$ & Target sets $X\subset K$ & Source\\
\midrule
\multicolumn{3}{@{}l}{\emph{The bound $V_K(X)$ for the least number of directions}}\\
finite products of ellipsoids and symmetric lattice tiles
 & every finite set & Theorem~\ref{mainproducts}(a)\\
the same products
 & every set whose coordinates in ellipsoids of dimension at least three
   are boundary points or centers & Theorem~\ref{mainproducts}(b)\\
products of ellipsoids of dimension at least $2048$, with one further
factor allowed as in the theorem
 & every set & Theorem~\ref{prod}\\
cones over ellipsoids and their truncations parallel to the base
 & every set & Theorem~\ref{frustum}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Related earlier results}}\\
every convex body & every nonempty compact set, with the total mass of a
 fractional cover in place of the number of directions
 & Gorodzha \cite[Prop.~1]{G}\\
convex hulls of two parallel convex sets, one of which fits into the
relative interior of the other after a translation
 & the whole boundary, exact number of directions, dimension at least three
 & Wu and Zhou \cite[Thm.~3.11]{W}\\
\bottomrule
\end{tabular}
\caption{The bodies and target sets for which this paper proves
$m_K(X)\le|X+K|/|K|$, and the closest earlier results.}
\label{results}
\end{table}

\subsection*{Results}
Ellipsoids are solid and may have any dimension at least one, so the
ellipsoids of dimension one are the intervals. A \emph{symmetric lattice
tile} is a convex body $B=-B$ whose translates by a lattice cover the
space and overlap only in null sets. All products below are finite and
nonempty. A \emph{coordinate} of a point in a product is its component
in one of the factors.

\begin{theorem}\label{mainproducts}
Let $K$ be a product of ellipsoids and symmetric lattice tiles.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Inequality \eqref{goal} holds for every finite set $X\subset K$.
\item Inequality \eqref{goal} holds for every set $X\subset K$ such that
each point of $X$ has, in each ellipsoid of dimension at least three,
a boundary point of that ellipsoid or its center as its coordinate.
\end{enumerate}
\end{theorem}

In (b) the coordinates in intervals, planar ellipses and tiles are
unrestricted. For compact $X$ as in (a) or (b) we prove more: there is a random
assignment of lights to targets for which the expected number of
distinct lights used on $X$ is at most $V_K(X)$. This is
Theorem~\ref{products}.

For $n\ge1$ write $B_n$ for the closed Euclidean unit ball in $\R^n$.
An \emph{ellipsoidal frustum} is an invertible affine image of
\[
 K_r=\{(a u,a):r\le a\le1,\ u\in B_n\},\quad n\ge1,\quad 0\le r<1 .
\]
At $r=0$ this includes every cone over an ellipsoid with apex
outside the base hyperplane.

\begin{theorem}\label{frustum}
Inequality \eqref{goal} holds for all target sets in any ellipsoidal
frustum.
\end{theorem}

\begin{theorem}\label{prod}
Inequality \eqref{goal} holds for every target set in every
product of ellipsoids of dimensions at least $2048$.
One may include one further factor $A$, a convex body that satisfies
\eqref{goal} for all compact target sets in $A$, in particular one
ellipsoidal frustum.
\end{theorem}

By Theorem~\ref{mainproducts}(b) the factor $A$ may also be a product of
intervals, planar ellipses and symmetric lattice tiles. Hence
\eqref{goal} holds for every target set in every product of ellipsoids
none of which has a dimension from $3$ to $2047$ inclusive.

For a single ellipsoid $K$ of any dimension \eqref{goal} also holds for
every target set $X$. If $X$ contains a boundary point of $K$, then any
lights that serve $X\cap\partial K$ serve all of $X$, because an interior
point accepts every light. Theorem~\ref{mainproducts}(b) applies to
$X\cap\partial K$, and $V_K(X\cap\partial K)\le V_K(X)$. If $X$ is nonempty
and has only interior points, one light suffices and $V_K(X)\ge1$. Hence
the factor $A$ in Theorem~\ref{prod} may also be a single ellipsoid of any
dimension.

We do not know whether \eqref{goal} holds for all infinite target sets in
the remaining products of ellipsoids. There a target may lie on the
boundary of one factor while its coordinate in another ellipsoid, of a
dimension from $3$ to $2047$, is an interior point other than the center.
The number $2048$ is sufficient for our estimates, and we do
not claim that it is optimal.

All these results count actual directions. The directions may depend on
the target set.

\subsection*{Earlier work}
Gorodzha \cite[Proposition 1]{G} bounds a fractional covering cost by
the same volume ratio, for every convex body. By approximation this bound
yields the sharp fractional form of the illumination conjecture. We
count directions instead of fractional weights, and only for the classes
above. Schejter \cite[Lemma 3]{S} uses the volume of a union of three
translates to study finite sets of boundary points of arbitrary convex
bodies. For whole bodies in ambient dimension at least three, Wu and
Zhou \cite[Theorem 3.11]{W} give an illumination formula covering the
cones and frusta of Theorem~\ref{frustum}. After reversing and rescaling
height, the smaller base lies in the relative interior of the larger
one. The planar triangles and strictly tapered trapezoids have
illumination number three by the planar classification recalled in
\cite[p.~191]{W}. Theorem~\ref{frustum} bounds the number of
lights for each target set by the volume ratio of that set.

In the companion paper \cite{A} we prove \eqref{goal} on arbitrary convex
bodies for boundary targets of which no direction illuminates three, and
\cite[Proposition 12.1]{A} proves \eqref{goal} for finite target sets on a
simplex, in particular on the planar triangles in Theorem~\ref{frustum}.
From \cite{A} we use only \cite[Lemma 7.1]{A}, in the proof of
Theorem~\ref{frustum}.

\subsection*{Method}
The main tool is an estimate for targets on the unit sphere, which may
be of independent interest. Theorem~\ref{flag} bounds the volume ratio
of a compact spherical set from below by the expected number of signs
used along the first axis of a random orthonormal frame plus the expected volume ratio of the
section of the set by the random equator perpendicular to it.
Section~\ref{sphericalproof} proves it by a formula on the walls of
spherical Voronoi cells. Iterating it gives a random assignment of
lights to boundary points. Section~\ref{finite} treats finite sets in
the whole ball with one random pair of opposite lights, and
Section~\ref{disk} treats all compact sets in the disk by a different
lift to the sphere, which leaves room for the targets on the random
dividing line. Section~\ref{productsection} combines the assignments in
products and proves Theorem~\ref{mainproducts}.
Section~\ref{frustasection} proves Theorem~\ref{frustum} by comparing
horizontal slices and bounding the overlaps among four translates.
Section~\ref{ballsection} proves Theorem~\ref{prod} with nearly opposite
lights, whose limiting cost controls the targets on random equators.

\section{Closures, spherical targets and random frames}\label{sphericalsection}

We first reduce \eqref{goal} to compact target sets.

\begin{lemma}\label{closure}
Let $K$ be a convex body and $X\subset K$. Then
$X+\intr K=\overline X+\intr K$, and the part of $\overline X+K$ outside
this open set is null. In particular $V_K(X)$ is well defined,
$V_K(X)=V_K(\overline X)$ and $m_K(X)\le m_K(\overline X)$. Thus
\eqref{goal} holds for $X$ if it holds for $\overline X$.
\end{lemma}
\begin{proof}
The equality of the two open sets is immediate. At each point in the
difference a translated copy of $K$ contains the point and has its
interior in the open set. Contracting an inscribed ball toward the
point precludes density one in the difference. Thus the difference is
null by the Lebesgue density theorem. Lights serving $\overline X$ serve
$X$.
\end{proof}

Recall that $B_n$ is the closed Euclidean unit ball in $\R^n$. Write
$\sphere$ for the unit sphere and $V_n=V_{B_n}$. For nonempty compact
$X\subset\sphere$ the set $X+B_n$ is a flower generated by $2X$ in the
sense of Milman, Milman and Rotem \cite[Definition 3]{MMR}. For compact
$X\subset\sphere$, let
\[
 h_X(u)=\max\big(\{0\}\cup\{\langle u,x\rangle:x\in X\}\big),
 \qquad P_n(X)=\Prb_u(h_X(u)>0),
\]
with $u$ uniform on $\sphere$. Since $|ru-x|\le1$ for $r>0$
is equivalent to $r\le2\langle u,x\rangle$, polar integration gives
\[
 V_n(X)=\E_u(2h_X(u))^n .
\]
For a unit vector $v$ write $H_v=v^\perp$ and take the volume
ratio for a subset of $H_v$ in its intrinsic Euclidean structure.

\begin{theorem}\label{flag}
For $n\ge2$ and compact $X\subset\sphere$,
\[
 V_n(X)\ \ge\ 2P_n(X)+\E_v V_{n-1}(X\cap H_v),
\]
where $v$ is uniform on $\sphere$.
\end{theorem}

\begin{corollary}\label{labels}
Choose a uniform ordered orthonormal basis. Assign each $x\in\sphere$
to the first basis vector with nonzero inner product, giving that
vector the sign making the inner product negative. For every compact
$X\subset\sphere$, the expected number of distinct signed vectors
used on $X$ is at most $V_n(X)$. In particular \eqref{goal} holds.
One may also include the origin, assigning it the negative of the
first basis vector.
\end{corollary}
\begin{proof}
The first axis contributes $2P_n(X)$ in expectation. Conditional
on it, the remaining basis is uniform in the equator and serves
$X\cap H_v$. Induct using Theorem~\ref{flag}, with the claim exact
in dimension one for subsets of the two endpoints. Adding the
origin costs $1-P_n(X)$ more in expectation and adds at least this
much volume ratio, by integrating on directions where $h_X=0$.
Each assigned vector lights its targets. The same basis is used for
all target sets. We bound the expectation for each fixed set.
\end{proof}

All the projected events here are measurable. For compact $X$ the
existence of a target with prescribed first signed index is a countable
union of closed conditions on the orthogonal group, by replacing
strict positivity by a margin $1/j$ and projecting a compact set.
The same argument applies to the support tests on equators.

\section{Proof of Theorem~\ref{flag}}\label{sphericalproof}

The empty set is immediate. In dimension two the integrand
$4h_X^2-2\one_{\{h_X>0\}}$ equals 2 on $X$. Each complementary arc
of length $\ell$ contributes, before normalizing by $2\pi$,
\[
 2\int_0^{\min(\ell/2,\pi/2)}(4\cos^2 t-2)\,dt\ge0 .
\]
The expected number of endpoints on a uniform diameter belonging
to $X$ equals twice its normalized arc measure, proving the theorem.

Take $n\ge3$ and first suppose $X$ finite and nonempty.
Write $\omega_j$ for the area of the unit $j$-sphere. Define
\[
 A(\theta)=\int_0^\theta\sin^{n-2}s\,ds,\qquad
 W(\theta)=\int_0^\theta\big((2\cos s)^n-2\big)\sin^{n-2}s\,ds.
\]
Differentiation gives
\begin{equation}\label{eqW}
 W(\theta)=A(2\theta)-2A(\theta)+
 \frac{\sin^{n-1}(2\theta)}{n-1}.
\end{equation}
In particular $W(0)=W(\pi/2)=0$.

\subsection*{Boundary integrals}
For an unordered pair of distinct points of $X$ let
\[
 F_{xy}=\{z\in\sphere:\langle z,x\rangle=\langle z,y\rangle=h_X(z)>0\}.
\]
On this wall write $h=h_X(z)=\cos\theta$, $L=\sin\theta$ and
use ordinary $(n-2)$-dimensional area $dz$. We claim
\begin{equation}\label{wall}
 V_n(X)-2P_n(X)=\frac1{\omega_{n-1}}\sum_{\{x,y\}}
 |x-y|\int_{F_{xy}}\frac{W(\theta)}{L^{n-1}}\,dz .
\end{equation}
On the cell where $x$ attains a positive maximum use the radial
vector field about $x$ pointing away from it with signed magnitude
$W(\theta)/\sin^{n-2}\theta$. Its spherical divergence is
$(2\cos\theta)^n-2$ by polar coordinates. There is no flux at the
equator or at the pole, since the field there tends to zero.
On the wall with $y$ the outward conormal is $(y-x)/|y-x|$,
and the radial unit vector $(hz-x)/L$ pairs with it to give
$|x-y|/(2L)$. Integrating the divergence and adding both sides
of each wall gives \eqref{wall}. A triple tie has codimension at
least two since three distinct sphere points cannot be collinear.

\subsection*{A larger equatorial set}
We use the convex hull before cutting, to retain control when passing
from finite sets to compact sets. For $C=\conv X$ write
\[
 H(v,u)=\max\big(\{0\}\cup\{\langle u,p\rangle:p\in C\cap H_v\}\big),
\]
where conditionally on $v$, the vector $u$ is uniform on the unit
sphere in $H_v$. We will bound $\E_{v,u}(2H(v,u))^{n-1}$, which
dominates the equatorial term in Theorem~\ref{flag}.

For almost every $v$ the heights of the points in $X$ are nonzero
and distinct. When $H(v,u)>0$, a maximizing point can be taken on
a segment $[x,y]$ with endpoints of opposite heights. Indeed the
convex combination problem has two equality constraints, the
weight sum and zero height, so an extreme solution has at most
two positive weights. For such a maximizer $p$, a functional
$u+\lambda v$ supports $C$ at $p$. To check this, require
$\langle u+\lambda v,x'\rangle\le\langle u,p\rangle$ for all
$x'\in X$. Each lower bound on $\lambda$ is at most each upper
bound by comparison with the point at height zero on the segment
joining the corresponding two targets. Both $x$ and $y$ maximize
the functional, since $p$ is between them.

Normalize this functional to a unit vector $z\in F_{xy}$. Conversely
for any such crossing pair and any $z\in F_{xy}$ put
\[
 e=(x-y)/|x-y|,\qquad \rho=|\operatorname{proj}_{H_v}z|,\qquad
 u=\operatorname{proj}_{H_v}z/\rho .
\]
The crossing point shows $H(v,u)=h/\rho$. The map from the sphere
in $e^\perp$ to that in $H_v$ has Jacobian
$|\langle v,e\rangle|/\rho^{n-1}$. The orthogonal projection of the
planes has absolute determinant $|\langle v,e\rangle|$ by their
common $(n-2)$-plane and the remaining angle. Projecting the unit
cone over a surface patch and integrating its radial extent shows
that normalization divides this determinant by $\rho^{n-1}$.
For generic $v$ the map is invertible. Thus, allowing multiple
coverage, the expected moment is bounded above by the sum over pairs
of the integrals on their walls of
\begin{equation}\label{project}
 \frac{(2h)^{n-1}}{\omega_{n-2}}\,
 \E_v\left[\one_{\{\text{opposite heights}\}}
 |\langle v,e\rangle|\,\rho^{-2n+2}\right]dz .
\end{equation}

\subsection*{Averaging a projected wall}
For fixed $z$ write
\[
 v=\frac{w+tz}{\sqrt{1+t^2}},\qquad x=hz+L b_+,\quad y=hz+L b_-,
\]
where $w$ is uniform on the unit sphere in $z^\perp$ and $b_\pm$
are unit vectors there. The independent slope $t$ has density
$(\omega_{n-2}/\omega_{n-1})(1+t^2)^{-n/2}$ by spherical coordinates.
The crossing condition puts $t$ between the two values
$-(L/h)\langle w,b_\pm\rangle$. In \eqref{project},
$\rho=(1+t^2)^{-1/2}$ and
$\langle v,e\rangle=\langle w,e\rangle/\sqrt{1+t^2}$. The exponent
of $1+t^2$ including the density is $p=(n-3)/2$.
Set
\[
 \Phi(a)=\int_0^a(h^2+L^2s^2)^p\,ds .
\]
Substituting $t=-Ls/h$ in \eqref{project} gives
\[
 \frac{2^{n-1}hL}{\omega_{n-1}}
 \E_w\Big[\langle w,e\rangle
 \big(\Phi(\langle w,b_+\rangle)-\Phi(\langle w,b_-\rangle)\big)\Big] dz .
\]
Since $L(b_+-b_-)=|x-y|e$, the scalar difference has the
sign of $\langle w,e\rangle$. For each unit $b\in z^\perp$,
rotational invariance gives
$\E[w\Phi(\langle w,b\rangle)]=b\,\E[r\Phi(r)]$, where $r$ is
a coordinate of $w$. Thus \eqref{project} equals
\[
 \frac{|x-y|}{\omega_{n-1}}F(h)\,dz,\qquad
 F(h)=2^{n-1}h\,\E[r\Phi(r)]
     =\frac{2^{n-1}h}{n-1}\,\E_s(h^2+L^2s^2)^p,
\]
with $s$ a coordinate of a uniform point on $S^n$ in $\R^{n+1}$.
Indeed $r$ has density proportional to $(1-r^2)^{(n-4)/2}$.
Integrating by parts moves the derivative to $\Phi$ and increases
the density exponent by one. The coefficient follows by setting
$\Phi(r)=r$ and using $\E r^2=1/(n-1)$.

\subsection*{Comparison of the two coefficients}
We first prove
\begin{equation}\label{scalar1}
 L^{n-1}F(h)\le hA(2\theta).
\end{equation}
Write $a=L^2$ and $C_n=1/\mathrm{B}(1/2,n/2)$ for the normalizing
constant of the density of $s$, using the beta function.
The change of variable $u=a(1-s^2)$ gives
\[
 L^{n-1}F(h)=\frac{2^{n-1}h C_n}{n-1}
 \int_0^a [u(1-u)]^p\sqrt{\frac{u}{a-u}}\,du.
\]
The mean of the increasing square root under the weight
$[u(1-u)]^p$ is at most its mean under $u^p$, since the ratio
of the weights is decreasing. This follows also by integrating the
product of the two oppositely signed differences over two independent
copies. The latter mean is
$(p+1)\mathrm{B}(p+3/2,1/2)=(n-1)/(2C_n)$. Substitution of
$u=\sin^2(s/2)$ in $A$ gives
$A(2\theta)=2^{n-2}\int_0^a [u(1-u)]^p\,du$, proving \eqref{scalar1}.

To compare with \eqref{wall} it now suffices by \eqref{eqW} to show
\begin{equation}\label{scalar2}
 (1-h)A(2\theta)+\frac{\sin^{n-1}(2\theta)}{n-1}
 \ \ge\ 2A(\theta).
\end{equation}
For $n=3$ the difference is $2h^3(1-h)$. For $n\ge4$ and
$h\ge1/\sqrt2$ the sine term suffices since
$A(\theta)\le L^{n-1}/((n-1)h)$ and $h(2h)^{n-1}\ge2$.
Suppose now $0<h\le1/\sqrt2$. For $n=4$ the difference is
\[
 h\left[L\left(2-h+\tfrac23 h^2+2h^3-\tfrac83h^4\right)-\theta\right].
\]
The polynomial in parentheses is at least
$2-h+\tfrac23h^2\ge 7/3-1/\sqrt2>\pi/2\ge\theta/L$.

For $n\ge5$, the ratio $2A(\theta)/A(2\theta)$ is nonincreasing
in $n$. Indeed compare the distributions of the sine for uniform
angles on $[0,\theta]$ and on $[\theta,2\theta]$. Below $L$ the
second interval contributes only a possible descending branch,
starting at $\sin(2\theta)$ if that is below $L$, with the same
density as the first interval on their overlap. Above $L$ only
the second contributes. The second density relative to the first
therefore increases in the weak sense, and weighting by successive
powers of the sine favors the second interval. For $n=5$,
\[
 A(\theta)=\frac{(1-h)^2(2+h)}3,\qquad
 A(2\theta)=\frac{4(1-h^2)^2(1+2h^2)}3.
\]
Here $2A(\theta)/A(2\theta)\le1-h$, since
\[
 2(1-h)(1+h)^2(1+2h^2)-(2+h)
 =h[1+2h(1+h)(1-2h^2)]\ge0 .
\]
This proves \eqref{scalar2}. We have bounded
$\E_{v,u}(2H(v,u))^{n-1}$ by $V_n(X)-2P_n(X)$.

\subsection*{Passage to compact sets}
Take increasing finite subsets with dense union in compact $X$.
Their positive-support probabilities and radial moments converge by
monotonicity. For almost every $v$, either $X$ lies strictly on one
side of $H_v$ or there are points on both sides. The remaining
directions belong to the boundaries of the two closed polar cones
and are null on the sphere by homogeneity. In the second case, the
sections of the increasing convex hulls are dense in
$(\conv X)\cap H_v$: approximate any point, then correct its height
by a vanishing weight on a fixed point of the dense subset with the
opposite height sign. Thus the section support functions truncated
at zero converge to $H(v,u)$ defined using the full convex hull.
Bounded convergence proves Theorem~\ref{flag} since the section of
the hull contains $X\cap H_v$.

\section{Finite targets in the whole ball}\label{finite}
Boundary coordinates are special in the flag argument. We now allow
all points of the ball but start with finite sets. We use the function
\[
 H(D)=2\arcsin(D/2)+D\sqrt{1-D^2/4}\qquad(0\le D\le2).
\]
For a finite nonempty set $X=\{x_i\}\subset B_n$, $n\ge2$, consider
the signs of
\[
 G\cdot(2x_i,1-|x_i|^2),
\]
where $G$ is standard Gaussian in $\R^{n+1}$. The two lights are
opposite horizontal components of $G$, with the sign chosen so that each
boundary target has negative pairing with its light. We discard the null
event that $G$ has zero horizontal component. Ties have
probability zero for fixed finite sets. For ties on the sphere one may
use the first remaining nonorthogonal axis of an orthonormal frame whose
first axis is the direction of the horizontal component of $G$, and one
may assign interior ties to either light.

\begin{theorem}\label{finiteclaim}
Let $n\ge2$ and let $X=\{x_i\}\subset B_n$ be finite and nonempty. The
expected number of signs of $G\cdot(2x_i,1-|x_i|^2)$ that occur on $X$
is at most $V_n(X)$.
\end{theorem}

\begin{proof}
A singleton gives equality. Put $P=\conv X$, assume at least two
distinct targets, and for an edge $[x_i,x_j]$ of $P$ put
$D_{ij}=|x_i-x_j|$. Let $\gamma_{ij}$ be the Gaussian probability
of the outer normal cone of the edge in the $(n-1)$-space
perpendicular to it. For a segment use one edge with $\gamma=1$.

\paragraph{Exterior volumes.}
Classify points by their nearest point in $P$. The parts of
$X+B_n$ projecting to vertices include the unit sectors of the
vertex normal cones, with total volume $|B_n|$. Above a point on
an edge at distance $s$ from one endpoint include the part of the
edge normal cone of radius $\sqrt{1-\min(s,D_{ij}-s)^2}$. This is
within unit distance of the nearer endpoint. Different relative
interiors give disjoint regions by uniqueness of the nearest point.
Integrating along edges, including when $P$ has smaller affine dimension,
yields
\[
 V_n(X)\ge 1+\sum_{ij}\gamma_{ij}q_n(D_{ij}),
\]
where $q_n(D)$ is the probability that a uniform point of $B_n$ has
first coordinate of magnitude at most $D/2$. The sum uses unordered
edges. The absolute coordinate density is proportional to
$(1-s^2)^{(n-1)/2}$ on $[0,1]$. The decreasing density ratio gives
$q_n(D)\ge q_2(D)=H(D)/\pi$. Also
\begin{equation}\label{atan}
 H(2z)\ge4\arctan z,\qquad 0\le z\le1 .
\end{equation}
The two sides agree at the endpoints and the derivative of the
difference is $4(\sqrt{1-z^2}-1/(1+z^2))$, changing sign once
from positive to negative.

\paragraph{Moving signs.}
For $0\le t\le1$, set $r_i=|x_i|$, $\alpha_i=2\arctan(t r_i)$,
$\xi_i=x_i/r_i$ when nonzero, and
$f_i(t)=(\sin\alpha_i\,\xi_i,\cos\alpha_i)$.
For a zero center take the north pole. By symmetry
\[
 S(t)=2\Prb\{\max_i G\cdot f_i(t)>0\}-1
\]
is the probability of seeing both signs. It starts at zero and is
Lipschitz by the union bound and the sign disagreement probability
of two directions, their angle divided by $\pi$.
For $0<t<1$ no two $f_i$ are parallel. With $G_i$ standard Gaussian
on $f_i^\perp$, differentiation gives
\[
 S'(t)=\sqrt{2/\pi}\sum_i
 \E\left[(G_i\cdot f_i')\one_{\{G_i\cdot f_j\le0\ \forall j\ne i\}}\right].
\]
Indeed change one test at a time and write $G=G_i+z f_i$ with $z$
independent standard normal. The threshold zero moves to
$-G_i\cdot f_i(t+\delta)/(f_i(t)\cdot f_i(t+\delta))$.
The other signs stabilize near $z=0$ for almost every $G_i$ as
$\delta\to0$. The length of the interval swept out divided by
$|\delta|$ is bounded by a constant times $|G_i|$, so dominated
convergence applies.

Rotate a standard Gaussian $g$ in $\R^n$ to $f_i^\perp$, sending
$\xi_i$ to $(\cos\alpha_i\,\xi_i,-\sin\alpha_i)$ and fixing
perpendicular vectors horizontally. The derivative pairing becomes
$2g\cdot x_i/(1+t^2r_i^2)$. The tests in the indicator become
\[
 g\cdot x_j\le
 \left(1-\frac{t^2|x_i-x_j|^2}{1+t^2r_i^2}\right)g\cdot x_i .
\]
This follows on multiplying the original pairing by
$(1+t^2r_j^2)/(2t)$ and substituting the double-angle identities.
The term of a zero center vanishes. For $g\cdot x_i>0$ these tests
imply $g$ lies in the ordinary normal cone $N_i$ of $P$ at $x_i$.
For $g\cdot x_i<0$ they follow from $g\in N_i$. Hence replacing
the indicator by $\one_{N_i}$ gives an upper bound for the signed
integrand. Integration in $t$ yields
\[
 S(1)\le\sqrt{2/\pi}\sum_i\E[(g\cdot a_i)\one_{N_i}(g)],
 \qquad a_i=\frac{2\arctan r_i}{r_i}x_i ,
\]
with $a_i=0$ at zero.

\paragraph{The edge sum.}
Nonvertices have null cones. Integrating the negative gradient of
the Gaussian density over each vertex cone gives
\[
 \E[g\one_{N_i}(g)]=\frac{1}{\sqrt{2\pi}}
 \sum_{j:\,ij\text{ edge}}\gamma_{ij}\frac{x_i-x_j}{D_{ij}} .
\]
Indeed a wall corresponds to a maximizing edge, with outward unit
normal $(x_j-x_i)/D_{ij}$. Maximizing faces of dimension at least
two give only sets of codimension at least two, and the flux at
infinity vanishes. It follows that
\[
 \pi S(1)\le\sum_{ij}\gamma_{ij}
       (a_i-a_j)\cdot(x_i-x_j)/D_{ij}.
\]
On an edge line at distance $h$ from zero, with coordinate $s$
measured from the perpendicular foot along $(x_i-x_j)/D_{ij}$,
the coordinate of the map $x\mapsto a$ is
$\int_0^1 2s/(1+u^2(h^2+s^2))\,du$.
For each $u$ its integrand has derivative in $s$ equal to
$2(A-u^2s^2)/(A+u^2s^2)^2$ with $A=1+u^2h^2$.
This is even and nonincreasing in $|s|\le1$. Thus the difference
along an edge of length $D$ is largest on the centered interval,
where the integrand difference is $2D/(A+u^2D^2/4)$. Setting $h=0$
increases this bound, and integrating gives $4\arctan(D/2)$.
Together with \eqref{atan} and the exterior volumes this proves
$1+S(1)\le V_n(X)$.
\end{proof}

\section{All compact targets in the disk}\label{disk}

In the plane a change of lift allows us to pay for the targets on
a random dividing line as well. For $u\in[0,1]$ put
\[
 b(u)=(1-u)\sqrt{(3+u)/8},\qquad
 L(u)=\sqrt{u+b(u)^2},\qquad
 F(x)=\frac{(x,b(|x|^2))}{L(|x|^2)} .
\]
For a uniform vector on $S^2$ use the sign of its pairing with $F(x)$.
As before the opposite horizontal directions serve the two signs.
Assign interior ties to the positive class. For ties on the unit
circle use two additional labels, one for each of the two possible
points, with its inward radial light. We discard the null event of
a vertical random vector.

\begin{theorem}\label{full}
For every compact $X\subset B_2$, the expected number of these labels
used on $X$ is at most $V_2(X)$.
\end{theorem}

\subsection*{The cost of a chord}
\begin{lemma}\label{chord}
For $x,y\in B_2$ with $|x-y|=D$, the spherical distance satisfies
\[
 d_{S^2}(F(x),F(y))\le H(D)-|\det(x,y)|.
\]
\end{lemma}
\begin{proof}
Write $f(u)=L(u)^2=(3+3u+u^2+u^3)/8$.
With $w=1-u$, Taylor's theorem gives
\[
 f(u)=1-w+w^2/2-w^3/8
 \ge 1-w+w^2/2-w^3/6+w^4/24\ge e^{-w}.
\]
We also have $4(b'(u)^2-L'(u)^2)\le1$. Indeed subtracting
the left side from one and multiplying by $8(3+u)(3+3u+u^2+u^3)$
gives $8(1-u)^2(u^2+3u+3)$.
The function $-b'(u)=(5+3u)/\sqrt{32(3+u)}$ is positive and
concave by differentiation. Also $L'$ is positive and convex:
differentiating the cubic $L^2$ four times gives
$(L^4 L''')'=-3L^3(L'')^2\le0$, and $L'''(1)=0$.
Comparing the averages of $-b'$ and $L'$ on an interval with
their midpoint values proves
\[
 (b(u)-b(v))^2-(L(u)-L(v))^2\le (u-v)^2/4.
\]

Set $u=|x|^2$, $v=|y|^2$, $T=(u+v)/2$, $z=D/2>0$, let $h$ be
the distance of the chord line from zero and put $\rho^2=h^2+z^2$.
The midpoint coordinate along the line relative to the perpendicular
foot has absolute value $|u-v|/(4z)$. Thus $T=\rho^2+(u-v)^2/(16z^2)$.
Writing $\alpha$ for the angle, we have
\[
 4L(u)L(v)\sin^2(\alpha/2)=
 4z^2+(b(u)-b(v))^2-(L(u)-L(v))^2\le4z^2(1+T-\rho^2).
\]
Since $L(u)L(v)\ge\exp(T-1)$,
$\sin^2(\alpha/2)\le z^2\exp(1-\rho^2)\le z^2(2-\rho)^2$.
The last step uses $\log(1+s)\ge s-s^2/2$ for $s=1-\rho$.
For $z\le\rho\le1$ we have $z(2-\rho)\le1$, and
\[
 \arcsin(z(2-\rho))-\arcsin z
 \le\int_\rho^1\frac{zr}{\sqrt{r^2-z^2}}\,dr
 =z(\sqrt{1-z^2}-h).
\]
Indeed the exact integrand is $z/\sqrt{1-z^2(2-r)^2}$, so use
$r(2-r)\le1$. The endpoint $z=1$ is immediate, as is $D=0$.
Now $2zh=|\det(x,y)|$.
\end{proof}

\subsection*{Which centers are visible}
Consider first finitely many distinct centers $X$ strictly inside
$B_2$. The boundary of $X+B_2$ is a cyclic tour of circular arcs
because every constituent disk contains the origin in its interior
and there are only finitely many circle intersections. Call the
centers of arcs of positive length visible.

\begin{lemma}\label{visible}
Almost surely, if both signs occur then both occur among the
visible centers.
\end{lemma}
\begin{proof}
Ignoring null events of ties or zero vertical or horizontal component,
the signs up to interchange are those of
\[
 f(x)=b_0(|x|)+v\cdot x,\qquad
 b_0(r)=(1-r^2)\sqrt{3+r^2},\qquad v\ne0 .
\]
The radial term is strictly concave on the disk. Thus a negative
value forces a negative value at some vertex of $\conv X$.
Any vertex is visible by strict exposure and the support point
of its added disk. The same observation gives a positive visible
center if $v\cdot x>0$ for some center.

Align $v$ with the positive first axis. The zero locus in the disk
is a smooth arc joining the endpoints of the perpendicular diameter.
For each fixed second coordinate strictly between $-1$ and 1, the
first derivative in the horizontal direction is positive on the
left half of the disk, and the values at the left endpoint and the
vertical axis have opposite signs. The outward unit normal $n$ of
the positive region along the arc satisfies $n\cdot v<0$.

We verify that its curvature is at most one. With $u=r^2$,
\[
 D_0=b_0-rb_0'=\frac{3+3u+2u^2}{\sqrt{3+u}},\quad
 b_0'=-\frac{r(5+3u)}{\sqrt{3+u}},\quad
 b_0''=-\frac{15+27u+6u^2}{(3+u)^{3/2}} .
\]
The radial component of $n$ is $c=D_0/(r|\nabla f|)>0$.
Resolving the tangent into radial and transverse components gives
curvature $c[A c^2+C(1-c^2)]$, where $A=-b_0'/D_0$ and
$C=-rb_0''/D_0$. The inequality $A\le1$ follows from
$(1-r)^2(2r^2+r+3)\ge0$, and $C\le3/2$ follows from
\begin{align*}
 &3(3+u)(3+3u+2u^2)-2r(15+27u+6u^2)\\
 &\hspace{10mm}=3(1-r)(9-r+11r^2-7r^3+2r^4-2r^5)\ge0.
\end{align*}
The curvature is therefore positive and at most $c(3-c^2)/2\le1$.

For any point $z$ on the arc, the open unit disk about $z-n(z)$,
restricted to $B_2$, lies in $f>0$. Indeed the normals move
monotonically within an open semicircle. For any other point $w$,
integrating the tangent parametrized by normal angle from $z$ to $w$
gives
\[
 n(w)\cdot(w-z)\ge 1-n(w)\cdot n(z).
\]
The integrand is the radius of curvature times the sine of the
remaining angle, and that radius is at least one. This works in
either orientation. The disk thus lies strictly inside every
tangent half-plane. Every point of $B_2$ with $f\le0$ fails the
strict test at the arc point of the same second coordinate.

Now let $x$ be a positive center with $v\cdot x\le0$. A nearest
point $z$ on the arc cannot be an endpoint $(0,\pm1)$, since the
inward tangent $(-|b_0'(1)|,\mp |v|)$ there has positive pairing
with $x-z$. Thus $x$ lies on the inward normal at $z$ at distance
less than two, so $|x-(z-n(z))|<1$. Every negative center is
strictly farther than one from $z-n(z)$ since it is interior to
$B_2$ and has a neighborhood of negative values. A small perturbation
of $z-n(z)$ stays in the disk about $x$, outside all disks of negative
centers, and on a ray with a unique largest radial endpoint. The
outermost disk on that ray contains the perturbed point, hence its
center is positive and visible.
\end{proof}

\subsection*{Area and sign changes}
For finite interior centers put $U=X+B_2$. Summing over all switches
$x\to y$ in the counterclockwise tour, with $D=|x-y|$, gives
\begin{equation}\label{area}
 2|U|=2\pi+\sum_{x\to y}\big[H(D)+\det(x,y)\big].
\end{equation}
At a switch point $w$ the normal jumps clockwise from $w-x$ to
$w-y$ through $2\arcsin(D/2)$. Indeed the two circles intersect
transversely and the outgoing radial derivative is larger. The
logarithmic radial derivative equals minus the tangent of the signed
angle from the ray to the normal, always in $(-\pi/2,\pi/2)$.
This also handles a multiple intersection by taking the incoming
and outgoing arcs. The normals along the arcs therefore turn through
$2\pi+\sum 2\arcsin(D/2)$ in total. In the area integral of
$\det(w,dw)$ each arc contributes its angular length and the
determinant of its center with its endpoint displacement. The latter
terms contribute at each switch
$\det(x-y,w)=\det(x,y)+D\sqrt{1-D^2/4}$ by the clockwise jump,
proving \eqref{area}.

Let $S(X)$ denote the probability that both strict signs occur.
By Lemma~\ref{visible}, a split forces at least two changes in
the cyclic list. The probability of change at a given switch is
$d_{S^2}(F(x),F(y))/\pi$. Using Lemma~\ref{chord} in \eqref{area}
we obtain
\begin{equation}\label{surplus}
 2|U|-2\pi(1+S(X))\ \ge\ 2\sum_{x\to y}\max(0,\det(x,y)).
\end{equation}

\subsection*{Paying for boundary ties}
For nonempty compact $X$ take increasing finite subsets with dense union,
including angular $\varepsilon_j$-nets of $Y=X\cap S^1$ when
nonempty, with $\varepsilon_j\downarrow0$. Apply a common scaling
factor $a_j<1$ tending to one to each finite family. Volumes converge:
the unions converge in Hausdorff distance and each point of
$X+\intr B_2$ is eventually covered. The remaining boundary has
measure zero by Lemma~\ref{closure}. The strict split probabilities converge too, since strict
signs persist. The exceptional case of a supporting plane through
zero touching the lifted compact set is null by the polar cone
boundary argument. The initial signs therefore use $1+S(X)$ labels
in expectation.
The expected extra count is the arc length $\ell(Y)$ divided by
$\pi$, by uniformity of the two perpendicular points.

To bound the right side of \eqref{surplus}, fix small $\delta>0$
and consider the gaps of length at most $\delta$ between successive
net points. Their total length is at least
$\ell(Y)-4\pi\varepsilon_j/\delta$, since at most $2\pi/\delta$
larger gaps occur and each contains points of $Y$ only within
$\varepsilon_j$ of its endpoints. At a net angle the corresponding
scaled center uniquely attains the largest radial endpoint by
equality in the triangle inequality. In particular no switch occurs at a
net angle. Between the endpoints of any
short gap the radial function is at least $2-O(\delta^2)-o_j(1)$
by following one of those two disks. By the cosine law every active
center there has radius at least $1-O(\delta^2)-o_j(1)$ and its
argument differs from the ray by $O(\delta)+o_j(1)$. Unwrap these
arguments in the short sector. At each switch the positive determinant
part is at least $1-O(\delta^2)-o_j(1)$ times the positive part of
the angular change of centers, by the sine formula. These positive
changes sum to at least the gap length by telescoping. First taking
the lower limit in $j$ and then decreasing $\delta$ to zero, the
sum of positive determinants has lower limit at least $\ell(Y)$.
This proves Theorem~\ref{full} by \eqref{surplus}.

\section{Product targets}\label{productsection}

We use an assignment on a subset $S$ of a convex body $B$. For
each choice of the randomness, label every point in $S$, with
one common light for all points of any given label. We also allow
multiple labels at a point, in which case each label must serve it.
The required property is that for each fixed compact $X\subset S$
the expected number of labels meeting $X$ is at most $V_B(X)$.
We only need compact $S$, finitely many possible labels, and
membership relations which are countable unions of compact sets in
the parameter and the target. All conclusions then extend from
compact targets to countable unions of compact targets by increasing
unions.

\begin{lemma}\label{tile}
Let $B=-B$ tile Euclidean space by translations by a lattice
$\Lambda$, up to null sets. There is such an assignment on all of $B$.
\end{lemma}
\begin{proof}
The locally finite translates cover the space by closedness and have
disjoint interiors. The boundary of $B$ is covered by finitely many
neighboring translates, as is seen by approaching it from outside.
Each intersection lies in a supporting hyperplane by separation.
Thus $B$ is a polytope: the finitely many supporting half-spaces
already define it, as one sees on rays from an interior point.

Choose $z$ uniformly in a bounded half-open fundamental parallelepiped
of volume $|B|$, the latter equality following by integrating the
tiling. Label $b$ by every $\lambda\in\Lambda$ with
$y=z+\lambda\in b+B$. There is at least one, and only finitely
many lattice elements can occur as $b,z$ vary. Discard the null
set of shifts with some such $y$ orthogonal to a facet normal.
For every outward normal $a$ of a facet at $b$, the inclusion
$b-y\in B$ gives $\langle a,y\rangle\ge0$, hence strict positivity.
The vector $-y$ illuminates $b$. A label meets $X$ exactly when
$z+\lambda\in X+B$, so averaging the count gives $V_B(X)$ by
integration over the fundamental domain.
\end{proof}

The next theorem contains Theorem~\ref{mainproducts}.

\begin{theorem}\label{products}
Let $B$ be any finite product of ellipsoids and centrally symmetric
convex bodies tiling by a lattice. Suppose each point in $X\subset B$
has in each ellipsoid coordinate of dimension at least three either
a boundary point of that ellipsoid or its center. Then $m_B(X)\le V_B(X)$.
If $X$ is finite there are no coordinate restrictions at all. For each
compact $X$ covered by either assertion, independent labels
in the factors give an expected number of distinct label tuples on $X$
of at most $V_B(X)$, using the same assignment for all compact subsets of $X$.
\end{theorem}
\begin{proof}
The allowed domain in each factor is closed, and it is the whole factor
for intervals, planar ellipses and tiles.
For the high-dimensional ellipsoids use Corollary~\ref{labels}
for boundary points and the center, or Theorem~\ref{finiteclaim}
on any finite domain. For planar ellipses use Theorem~\ref{full},
and for intervals and the other tiles use Lemma~\ref{tile}, all after
affine changes. The label relations are countable unions of compact
sets by the finite sign and equality tests on bounded parameters,
using normalized vectors and bounded shift domains. For two factors $A,B$
take independent labels and use pairs, appending the two lights.
Steps can be shortened by convexity. Fix compact $X$ in the
product of allowed domains. For a choice in $B$, write $X_l$ for
the projection on $A$ of the targets whose second coordinate has
label $l$. These projections are countable unions of compact sets.
Conditionally, the expected pair count times $|A|$ is at most
$\sum_l |X_l+A|$. In this sum the multiplicity at $u$ equals the
number of labels in $B$ meeting
\[
 R_u=\{b:\text{some }(a,b)\in X\text{ has }u-a\in A\}.
\]
This is a compact set. The expected multiplicity is bounded by
$|R_u+B|/|B|$, precisely the volume of the $u$-slice of
$X+(A\times B)$ divided by $|B|$. Integration proves the bound.
All counts used with Fubini are measurable by projection of countable
unions of compact sets, since the membership relations have this
form and the containment tests in the bodies are closed. Iteration
proves the compact assertion.

For arbitrary $X$ use its closure and Lemma~\ref{closure}. The closure
satisfies the same restrictions, since the allowed domains are closed.
\end{proof}

\section{Ellipsoidal frusta}\label{frustasection}

We prove Theorem~\ref{frustum}. We first record a consequence of
Theorem~\ref{flag} that applies to the base of a cone.

\subsection*{Lights needed on the sphere}
Recall from Theorem~\ref{flag} that for compact $Y\subset\sphere$ and
$n\ge2$
\begin{equation}\label{flagtwo}
 V_n(Y)\ge2P_n(Y)+\E_v V_{n-1}(Y\cap v^\perp)
\end{equation}
in the intrinsic metric of the equator, with $v$ a uniform unit vector.
In dimension one the endpoint count is exact.

\begin{lemma}\label{balance}
For compact $Y\subset\sphere$ with $m_{B_n}(Y)=j\ge2$, $V_n(Y)\ge2j-2$.
For $j\ge3$ and every unit $v$, the equatorial set needs at least
$j-1$ lights in $v^\perp$.
\end{lemma}
\begin{proof}
There is no open hemisphere containing $Y$, so $0\in\conv Y$ and
$P_n(Y)=1$. Indeed the exceptional directions of zero support are
on the boundary of the polar cone, null on the sphere by homogeneity.
If the equator is empty, $\pm v$ suffice. Otherwise replace one
equatorial light $w$ by $w+Mv,w-Mv$ and keep the other lights.
The better pairing of the two is at most the original pairing.
Thus the equatorial cover extends to a neighborhood independent of
$M$. On its compact complement the magnitude of the pairing with $v$
is bounded below, so large $M$ suffices. The equatorial lower bound
follows. Induct on dimension with \eqref{flagtwo}, starting with $j=2$
or the two endpoints in dimension one.
\end{proof}

\subsection*{Reduction to four translates}
We prove Theorem~\ref{frustum} in the given coordinates, since both
sides are affine invariant. Use compact targets and discard interior
points if there are boundary targets. The cases $m=m_{K_r}(X)\le1$
are immediate. If $m=2$ take any $q\in X$ and apply
\cite[Lemma 7.1]{A} with $Q=\{q\}$ and $T=K_r$. It says that for
compact $X\subset\partial K_r$, compact $T$ and finite $Q$ the volume of
$(X+T)\setminus(Q+K_r)$ is at least the volume of the set of all
$t\in T$ for which some point of $X$ is illuminated by none of the
vectors $t-q$, $q\in Q$. Since here no single
vector $t-q$ lights $X$, the volume of $(X+K_r)\setminus(q+K_r)$
is at least $|K_r|$, as required.

Assume $m\ge3$, write $Y=\{u:(u,1)\in X\}$ and
$l=m_{B_n}(Y)$. Then $m\le l+1$. Tilt the base lights slightly
toward decreasing height. Indeed if $u+t v\in\intr B_n$ then
$(u'+tv)/(1-\varepsilon t)\in\intr B_n$ for nearby $u'$ and
small positive $\varepsilon$ with $1-\varepsilon t>r$. A finite
subcover makes the tilt uniform. A vertical upward light serves
every point below height one. In particular $l\ge2$.

At height $1+t$, $r\le t\le1$, the upper translates have slice
$Y+tB_n$. Its volume divided by $|tB_n|$ is at least $V_n(Y)$
for $t>0$. To see this first take a finite list, scale by $1/t$
and count the new volume in each translate. For the center $y/t$,
the part of $B_n$ covered by earlier copies is the intersection with
the union of $B_n+(y'-y)/t$ over earlier $y'$. Inside $B_n$ those
parts increase with $t$ by convexity. Use increasing finite
approximations with dense union and Lemma~\ref{closure}.
Integrating the ratio with probability density
$(n+1)t^n/(1-r^{n+1})$ gives a lower bound of $V_n(Y)$ for the
normalized upper volume. The compact set $A=Y\cap\sphere$ needs $l$
lights, so this is at least $2l-2$ by Lemma~\ref{balance}.
If $l\ge3$ we are done. Any target at height $r$ gives one further
translate disjoint from the upper translates up to a null set by
height alone, which also suffices.

We may therefore take $m=3$, $l=2$, with no lower target. Put
\[
 Z=\{u\in\sphere:(au,a)\in X\text{ for some }a>r\}.
\]
This is compact by the exclusion of the lower base. If two lights
served $Z$ on the ball, tilt them down slightly as above to serve
the corresponding points at height one. They then serve every
point on the same generators at heights greater than $r$, by scaling
the step and shortening it as necessary. Interior points of the
upper base also accept the downward tilt. This contradicts $m=3$.
It excludes $n=1$. We now have
\begin{equation}\label{equator}
 0\in\conv A,\qquad V_n(Z)\ge4,\qquad
 0\in\conv(Z\cap e^\perp)\quad\text{for every unit }e
\end{equation}
by Lemma~\ref{balance} and separation.

\subsection*{An ordered slice bound}
Suppose $r>0$. Order finitely many targets $(a_i x_i,a_i)$ from
$Z$ by nonincreasing height, choosing one witnessing height per
direction. For $(tu,t)\in K_r$ an overlap of its translate by
target $i$ with an earlier translate $j$ implies
\[
 u=(a_j/t)(x_j-x_i)+((a_j-a_i)/t)x_i+
       (1-(a_j-a_i)/t)v,\qquad v\in B_n,\quad t-(a_j-a_i)\ge r .
\]
Thus $u-(a_j/t)(x_j-x_i)\in B_n$, whence also
$u-(r/t)(x_j-x_i)\in B_n$ by convexity. At input height $t$ each
new part therefore contributes at least $t^n$ times the corresponding
new volume for unit balls with centers $(r/t)x_i$. Integrate and
pass to a dense family as above. By Brunn--Minkowski and
$B_n+cZ=c(B_n+Z)+(1-c)B_n$ for $0\le c\le1$,
\begin{align*}
 V_{K_r}(X)&\ge\frac{n+1}{1-r^{n+1}}\int_r^1 t^n V_n((r/t)Z)\,dt\\
 &\ge \frac{(1+r(4^{1/n}-1))^{n+1}-(r4^{1/n})^{n+1}}{1-r^{n+1}} .
\end{align*}
The last bound is nondecreasing in $r$, since it averages the
decreasing function $(1+(4^{1/n}-1)/s)^n$ against density proportional
to $s^n$ on $[1,1/r]$. It exceeds three at $r=3/5$ in dimension
$n=2$, and at $r=2/3$ for $n=3,4$ (substitute the lower bounds
$1.58,1.414$ for $4^{1/n}$ respectively inside the integral).
Thus in these dimensions we need only treat smaller $r$.

\subsection*{Overlap bounds}
Use volumes normalized by $|K_r|$. Raising the lower center
$(bu,b)$ of a pair to the height of $(av,a)$, $b\le a$, cannot
decrease overlap. Indeed if $T\in K_r$ and
$T+(bu,b)-(av,a)\in K_r$, increasing $b$ to $a$ adds a vector
in the forward cone while the final height is still at most one.
For two equal heights the normalized overlap at horizontal
separation $2z$ is at most $G_n(z)/(1-r^{n+1})$, where
\[
 G_n(z)=\int_z^1(n+1)t^n g_n(z/t)\,dt,\qquad
 g_n(s)=\frac{2|B_{n-1}|}{|B_n|}\int_s^1(1-w^2)^{(n-1)/2}\,dw .
\]
Here $g_n$ is the unit-ball overlap ratio at separation $2s$ by
slicing. Extend it by zero for $s>1$. Both functions are decreasing
and convex. The coordinate density ratio shows $g_n$ decreases
with $n$. For $n\ge5$ every horizontal slice gives the bound
$g_5(z)$ without the truncation factor. For $n=3,4$,
$G_n(z)\le g_5(z)$ as well. Use $g_3(s)=1-3s/2+s^3/2$ up to
one and increase the height distribution to the stochastically
larger density $5t^4$. Integration gives
\[
 B(z):=g_5(z)=1-15z/8+5z^3/4-3z^5/8.
\]
In the plane interchanging the two integrals and integrating
$\sqrt{1-w^2}/w^3$ gives
\[
 G_2(z)=1-\frac2\pi\left(\arcsin z+2z\sqrt{1-z^2}
                 -z^3\log\frac{1+\sqrt{1-z^2}}{z}\right)
 \quad (0<z\le1).
\]

\subsection*{Four centers}
Choose $v,w\in A$ of maximum separation, $e=(v-w)/|v-w|$,
$b=(v+w)/2$ and $\lambda=|b|$. Then
$v,w=b\pm\sqrt{1-\lambda^2}\,e$. By \eqref{equator} and
Carath\'eodory, a combination of at most $n+1$ points of $A$ gives
zero. Pairing with the point of largest weight gives a pair with
dot product at most $-1/n$. Thus $\lambda^2\le(1-1/n)/2$.
We use the two upper points corresponding to $v,w$.

One choice of two more targets has directions
$u,u'\in Z\cap e^\perp$ with $b\cdot u\le0$ and $u\cdot u'\le0$,
chosen successively by \eqref{equator}. Write $a$ for the larger
of their heights. Their union of translates has volume at least
$1+a/2$, since the shift has length at least $a$ and every chord
of $K_r$ has length at most two. Indeed the squared distance between
points at heights $c,d$ is at most $(c+d)^2+(c-d)^2\le4$, and
on lines along the shift at least a fraction $a/2$ of each chord
is uncovered by its translate. If $a\le1/2$, retain this entire
union and count the union of all upper translates indexed by $Y$
only at heights $1+t$ with $t>a$.
These parts are disjoint. Their total is at least
\[
 1+a/2+2(1-a^{n+1})/(1-r^{n+1})\ge3 ,
\]
using the upper slice bound and $n\ge2$. Thus when using this pair
we may take $a>1/2$.

For $n=2$ the two equatorial directions are opposite. We have
$\lambda\le1/2$, so the upper pair has half-distance at least
$\sqrt3/2$ and the equatorial pair, after raising, has half-distance
$a>1/2$. The four cross pairings after raising are two each of
$\lambda,-\lambda$. Since $c\mapsto G_2(\sqrt{(1-c)/2})$ is
increasing and convex, the sum of these four costs is largest at
$\lambda=1/2$. All six overlaps therefore sum to at most
\[
 \frac{3G_2(1/2)+3G_2(\sqrt3/2)}{1-r^3}<1 .
\]
Indeed $1-r^3>3/4$ and
\[
 G_2(1/2)+G_2(\sqrt3/2)
 =1-\frac{2\sqrt3-(\log(2+\sqrt3)+3\sqrt3\log\sqrt3)/4}{\pi}
 <1/4 ,
\]
using $1.73<\sqrt3<1.74$, $\log4<1.4$, $\log\sqrt3<0.56$
and $\pi<22/7$.

For $n\ge3$ we use $B$ and require an overlap sum before the
truncation factor below $4/5$ if $n=3,4$, since
$1-(2/3)^4>4/5$. For $n\ge5$ a sum below one suffices.
When $\lambda\le1/3$ use the same equatorial pair. The upper
pair has half-distance at least $\sqrt{8/9}$ and the raised
equatorial pair at least $1/(2\sqrt2)$. The cross pairings are
at most zero for $u$ and at most $1/3$ for $u'$. Thus our sum
before any truncation factor is at most
\[
 B(0.94)+2B(0.70)+2B(0.57)+B(0.35)
 <0.001+2(0.054)+2(0.141)+0.396<4/5 .
\]

For $\lambda\ge1/3$ choose instead a third upper point of direction
$y\in A$ with $b\cdot y\le0$, and a fourth target of direction
$z\in Z\cap e^\perp$ with $z\cdot y\le0$. These choices follow
from \eqref{equator}. The first condition distinguishes $y$ from
$v,w$, and the second distinguishes $z$ from $y$. The two pairings
of $y$ with $v,w$ have nonpositive sum and are each at least
$2\lambda^2-1$ by maximal separation. The pairings of $z$ with
$v,w$ are at most $\lambda$. The cost
$c\mapsto B(\sqrt{(1-c)/2})$ is increasing and convex, so the two
costs involving $y$ and $v,w$ sum to at most the sum at the
opposite extremes $\pm(1-2\lambda^2)$. This bounds the six costs by
\[
 J(\lambda)=B(\lambda)+2B(\sqrt{1-\lambda^2})+
        B(1/\sqrt2)+2B(\sqrt{(1-\lambda)/2}).
\]
This is convex by composition of decreasing convex functions with
concave arguments. For $n=3,4$ we have $\lambda\le\sqrt{3/8}<5/8$.
Direct rational substitution gives
\begin{align*}
 J(1/3)&\le B(1/3)+2B(0.94)+B(0.70)+2B(0.57)
           <0.420+0.002+0.054+0.282,\\
 J(5/8)&\le B(5/8)+2B(0.78)+B(0.70)+2B(0.43)
           <0.10+0.046+0.054+0.58 .
\end{align*}
Both are below $4/5$. For $n\ge5$ use $\lambda\le1/\sqrt2$ and
$J(1/\sqrt2)\le4B(0.70)+2B(0.38)<4(0.054)+2(0.36)<1$.
In all cases where four centers were needed we can therefore
subtract their six overlaps from four and retain at least three.
This proves Theorem~\ref{frustum}.

\section{Products of high-dimensional balls}\label{ballsection}

We prove Theorem~\ref{prod}.

\subsection*{Limiting labels in products}
We give a sufficient condition to append factors to a body $A$
satisfying \eqref{goal}. For a new factor $B$ take random parameters
and a finite list of closed subsets of $B$ called limiting cells.
Suppose for each parameter outside a fixed null set that for every
positive integer $N$ one has a list of actual lights indexed by the
same labels and an assignment of each point to a light serving it.
Require that if $b_j\to b$ and the points $b_j$ have label $i$ at
indices $N_j\to\infty$, then $b$ belongs to limiting cell $i$.
Require also that for each compact $X\subset B$ the expected number
of limiting cells meeting $X$ is at most $V_B(X)$. All relations
between parameters and membership in a limiting cell used here are
countable unions of compact sets, so projected incidence tests against
compact sets are measurable.

Independent products of these systems again satisfy the requirements.
We adapt the projection argument in the proof of Theorem~\ref{products}.
For two factors and a fixed compact target set, condition on the second
system. Project the targets in each second cell to the first factor.
The expected count of label pairs times the first body volume is at
most the sum of volumes of these projections plus the first body
in the sense of Minkowski addition. At a point $u$ in the first
space the multiplicity is the number of second cells meeting
\[
 R_u=\{b:\exists a,\ (a,b)\text{ is a target and }u-a
                          \text{ belongs to the first body}\}.
\]
This set is compact. Averaging and integrating in $u$ proves the
claim by Fubini, since the slice of the sum of the targets and the
product body is $R_u+B$ for second body $B$. The actual lights are
paired and steps shortened by convexity.

For $A\times B$ where only $B$ has such labels, let $Y_i\subset A$
be the compact projection of the targets in limiting cell $i$.
Choose $m_A(Y_i)$ lights covering each $Y_i$. Their service regions
are relatively open. For fixed good parameters and all sufficiently
large $N$, these lights cover the projections for label $i$ in the
actual assignment, since otherwise compactness and a subsequence
contradict the limiting-cell condition. This works simultaneously
for all labels including empty ones. Adjoining light $i$ in $B$
therefore gives the pointwise bound
\[
 m_{A\times B}(X)\le\sum_i m_A(Y_i)\le\sum_i V_A(Y_i).
\]
We average only the measurable rightmost sum. The same slice
argument bounds its mean by the required volume ratio. For $B$ alone the actual count of used labels
is eventually no larger than the number of limiting cells meeting
the compact target set, again by taking subsequences. Thus either
case gives \eqref{goal} for compact sets and hence all sets.
We do not bound the expected count at a fixed finite $N$.

\subsection*{A nearly opposite pair of lights}
Let $X\subset B_n$ be compact and nonempty. In this section define
$\mathcal W(X)=V_n(X)-1$
and let $S(X)$ be the probability that both strict signs occur in
the test $G\cdot(2x,1-|x|^2)$ of Section~\ref{finite} on $X$, for standard Gaussian
$G\in\R^{n+1}$. Put $Y=X\cap\sphere$. Take a uniform orthonormal
frame $e_1,\ldots,e_n$ with $e_1$ in the direction of the first
$n$ entries of $G$, and conditionally uniform completion.
Write $z_i=e_i\cdot x$, $\varepsilon=1/N$ and
$t=G_{n+1}/|(G_1,\ldots,G_n)|$. Take the lights
\[
 e_1,\quad -e_1+\varepsilon e_2,\quad -e_2+\varepsilon e_3,
 \quad\ldots,\quad -e_{n-1}+\varepsilon e_n,\quad -e_n .
\]
On the sphere assign the first light with negative pairing. Failure
would force $0\le z_1\le\varepsilon z_2\le\cdots\le
\varepsilon^{n-1}z_n\le0$. In the interior assign the first light
if $F=2z_1+t(1-|x|^2)\le0$ and the second otherwise.
Use limiting cells $F\le0,F\ge0$, and for light $j+1$, $2\le j\le n$,
use the spherical cell $z_1=\cdots=z_{j-1}=0$, $z_j\ge0$.
The inequalities for the first successful light give precisely
the needed inclusion for limits. In particular, reaching light
$j+1$ requires $0\le z_1\le\cdots\le\varepsilon^{j-1}z_j$ with
the corresponding intermediate powers.

The initial two limiting cells cost $1+S(X)$ in expectation. A
supporting zero contact of the lifted set is null by the polar
cone argument. The remaining cells cost half the expected number
of signed frame labels on $Y$ beyond the first axis by sign symmetry,
conditioning at each preceding equator and again discarding supporting
zero contacts. Call this cost $\mathcal H(Y)$, with $\mathcal H(\varnothing)=0$.
For nonempty $Y$, put $s=S(Y)$. We have
\begin{equation}\label{cost}
 \mathcal H(Y)\le (\mathcal W(Y)-s)/2,\qquad
 \mathcal H(Y)\le \frac{s(1+s)}{2(1-s)}\quad(s<1).
\end{equation}
The first estimate uses Corollary~\ref{labels}. For the second, every compact
subset of $Y$ in a linear subspace has sign-split probability there
at most $s$, by projecting a standard Gaussian. Cutting it by a
random equator leaves a nonempty set only upon a split, almost surely.
After $j$ cuts the survival probability is at most $s^j$, and the
conditional cost at the next axis at most $(1+s)/2$ on survival.
Sum from $j=1$.

\subsection*{Two groups or three separated points}
We show that $S(X)+\mathcal H(Y)\le \mathcal W(X)$ for $n\ge2048$. Put
\[
 q(D)=1-g_n(D/2),\qquad p(D)=4\arctan(D/2)/\pi .
\]
We recall the estimates shown in the proof of Theorem~\ref{finiteclaim}.
For any finite set of at least two centers, $S$ is at most the sum of
$p(D)$ over edges of the convex hull, weighted by the solid angle of
each edge normal cone in its perpendicular space. The excess $\mathcal W$
is at least the same weighted sum with $q$ replacing $p$.
A segment contributes one edge of weight one. Thus on any compact
set $C$ of diameter $D$, if $p\le c q$ on $[0,D]$, then
$S(C)\le c \mathcal W(C)$ by increasing finite approximation, since strict
splits persist. This includes singletons.

Since the lens of two unit balls lies in the ball about their midpoint
of radius $\sqrt{1-D^2/4}$, we have
$1-q(D)\le \exp(-nD^2/8)$. Hence $q(1/8)>49/50$.
By concavity $q(D)\ge D/2$, and up to $1/8$ we have
$q(D)\ge 8D(49/50)$. Using $p(D)\le2D/\pi$, monotonicity above
$1/8$, and $p(6/5)<7/10$ by the upper Taylor bound
$\arctan(3/5)\le3/5-(3/5)^3/3+(3/5)^5/5$, gives
\begin{equation}\label{small}
 S(C)\le
 \begin{cases}
 \mathcal W(C)/6 & \operatorname{diam} C\le1/4,\\
 5\mathcal W(C)/7 & \operatorname{diam} C\le6/5.
 \end{cases}
\end{equation}
We also have $p\le q_2\le q_n=q$ on $[0,2]$ by \eqref{atan} and the
comparison of $q_n$ with $q_2$ before it.

We may assume $Y$ nonempty. Write $\mathcal W=\mathcal W(X)$. If $\mathcal W\ge 2-s$,
the first estimate in \eqref{cost} and $S(X)\le1$ suffice.
If three centers are pairwise at distance at least $1/8$,
inclusion-exclusion gives $\mathcal W\ge2-3/50$. In the remaining range
$\mathcal W<2-s$ this implies $s<3/50$, so the second estimate
in \eqref{cost} gives $\mathcal H(Y)<1/10$ and we are done.

In the absence of such a triple, cover $X$ by the two closed
$1/8$-balls about diameter endpoints $x,y$ of separation $D$.
Let $C_1,C_2$ be their intersections with $X$, and put
$w=\max_i \mathcal W(C_i)\le \mathcal W<2$. The signed label count is subadditive
on unions. Each spherical part has split probability at most
$w/6$ by \eqref{small}. An empty spherical part has split probability
and cost zero. Hence
\[
 \mathcal H(Y)\le\frac{(w/6)(1+w/6)}{1-w/6}\le w/3 .
\]
For $\mathcal W\ge3/2$ this suffices since $1+\mathcal W/3\le \mathcal W$.
For $\mathcal W<3/2$ the same bound gives $\mathcal H(Y)\le5\mathcal W/18$. This and
\eqref{small} suffice if $D\le6/5$, since $5/7+5/18<1$.

Finally let $D>6/5$, renaming the endpoints so $\mathcal W(C_1)=w$.
The maximum distance $\delta$ from $x$ in $C_1$ is at most $1/8$
and at most $2w$ by $q(\delta)\ge\delta/2$. Along the axis from
$x$ toward $y$ the set $B_n+C_1$ extends at most $1+\delta$ beyond
$x$. Its intersection with $B_n+y$ therefore lies in a unit-ball
cap at coordinate $h=D-1-\delta>3/40$ measured from $y$ toward
$x$. This cap lies in a ball of radius $\sqrt{1-h^2}$ about its
base center. Its volume ratio is at most
\[
 (1-h^2)^{n/2}\le 2(1-h)\exp(-1023\cdot9/1600)
               \le(1-h)/100 .
\]
Consequently $\mathcal W\ge w+1-(2-D+2w)/100$. A split occurs within a
group or between $x,y$ up to null events. Since $p(2)=1$ and
$p'(D)\ge1/\pi$ on $[0,2]$, we conclude
\[
 S(X)+\mathcal H(Y)\le 2w/6+p(D)+w/3
 \le 1-(2-D)/\pi+2w/3\le \mathcal W .
\]
This proves the expected bound for the limiting cells and thereby
Theorem~\ref{prod}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{9}
\bibitem{A} D. Goel, \emph{Hadwiger's (1957) Illumination Conjecture Holds for Polytopes Where No Direction Illuminates Three Vertices}, preprint (2026),
\href{https://doi.org/10.5281/zenodo.25705722}{doi:10.5281/zenodo.25705722}.
\bibitem{Bo} V. G. Boltyanski, \emph{The problem of illuminating the
boundary of a convex body}, Izv. Mold. Fil. Akad. Nauk SSSR (1960),
no.~10 (76), 77--84 (in Russian).
\bibitem{G} Y. Gorodzha, \emph{Fractional illumination and the optimal
exponential rate in Hadwiger's covering conjecture},
\href{https://arxiv.org/abs/2609.23913}{arXiv:2609.23913} (2026).
\bibitem{H} H. Hadwiger, \emph{Ungel\"oste Probleme Nr.~20},
Elem. Math. \textbf{12} (1957), 121.
\bibitem{MMR} E. Milman, V. Milman and L. Rotem,
\emph{Reciprocals and flowers in convexity},
\href{https://arxiv.org/abs/1812.08709}{arXiv:1812.08709} (2018).
\bibitem{S} A. Schejter, \emph{Illumination of finite boundary sets
and convex bodies with prescribed cube corners},
\href{https://hexagonmath.org/pdf/2612.01032v1}{Hexagon 2612.01032v1} (2026).
\bibitem{W} S. Wu and Y. Zhou, \emph{On the illumination of a class
of convex bodies}, Contrib. Discrete Math. \textbf{14} (2019),
no.~1, 190--202.
\end{thebibliography}
\end{document}